\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=29mm,bottom=30mm,headheight=15pt,headsep=16pt]{geometry}

\usepackage{amsmath,amssymb,amsthm,graphicx,xcolor}
\usepackage{tikz}
\usepackage[hidelinks,
 pdftitle={Induced subgraphs of k-path irregular graphs for even k},
 pdfauthor={Guoqing Wang and Jun Yue},
 pdfsubject={Graph theory. Induced embeddings and degrees at the ends of paths},
 pdfkeywords={induced subgraph, k-path irregular graph, vertex degree, Erdos}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{problem}{Problem}
\newcommand{\dd}{\deg}
\newcommand{\ee}{\mathrm e}
\title{Induced subgraphs of $k$-path irregular graphs for even $k$}
\author{Guoqing Wang \and Jun Yue}
\date{}
\begin{document}
\begin{center}
{\LARGE Induced subgraphs of $k$-path irregular graphs for even $k$\par}
\medskip
{\large Guoqing Wang \qquad Jun Yue\par}
\end{center}
\begin{abstract}
A connected graph is $k$-path irregular if the ends of every path of
length $k$ have distinct degrees. In 1988, Alavi, Boals, Chartrand,
Oellermann and Erd\H{o}s asked for which even integers $k\ge2$ every
graph is an induced subgraph of a $k$-path irregular graph. In this
paper, we answer their question affirmatively for all even $k\ge2$.
For each fixed even $k$, an $n$-vertex graph admits such an embedding
in a graph of order $2^{O_k(n)}$ and maximum degree $O_k(n)$.
The bound on the maximum degree is best possible up to a constant factor.

\smallskip\noindent\textbf{Keywords.} Induced subgraph, $k$-path irregular graph, vertex degree.

\noindent\textbf{2020 Mathematics Subject Classification.} 05C07, 05C35.
\end{abstract}

\section{Introduction}\label{sec:intro}
All graphs are finite and simple. For a positive integer $k$, a connected
graph $F$ is \emph{$k$-path irregular} if the ends of every path of
length $k$ in $F$ have distinct degrees. The paths need not be induced.
Attwa et al.~\cite{attwa} and Chen, Liu and Zeng~\cite{clz} studied
the number of edges needed to force a path of prescribed length
with equal-degree ends.

The first embedding result concerns $k=2$. The $2$-path irregular
graphs are precisely the \emph{highly irregular graphs}, in which the
neighbors of each vertex have pairwise distinct degrees. In 1987, Alavi et al.~\cite{highly} proved that every graph of
order $n\ge2$ is an induced subgraph of a highly irregular graph of
order $4n-4$. A year later, Alavi, Boals, Chartrand, Oellermann and
Erd\H{o}s~\cite{original} extended this embedding result to every fixed
odd $k$, with a $k$-path irregular host of order $O_k(n)$.
They also posed the following problem.

\begin{problem}[{\cite{original}}]
For which even integers $k\ge2$ is every graph an induced subgraph
of a $k$-path irregular graph?
\end{problem}

Even for $k=4$, it does not suffice to distinguish the degrees of
the original vertices. In any $4$-path irregular host, the vertices
of a copy of $K_5$ must have pairwise distinct degrees. Attaching
different numbers of leaves to them achieves this, but leaves attached
to distinct clique vertices are joined by a path of length four.
In this paper, we settle the remaining even cases.

\begin{theorem}\label{thm:main}
Let $h\ge1$ be an integer. Every graph $G$ of order $n\ge1$ is
an induced subgraph of a $2h$-path irregular graph $F$ satisfying
$$
 \Delta(F)\le4n(2h+3)
 \quad\text{and}\quad
 |V(F)|\le 2n\bigl[\ee(2h+3)\bigr]^{4nh}.
$$
\end{theorem}

For fixed $h$, the linear dependence of $\Delta(F)$ on $n$ is
best possible. Indeed, if $n\ge2h+1$, any two vertices of $K_n$
are joined within the clique by a path of length $2h$. In any
$2h$-path irregular host $F$, these $n$ vertices must therefore
have distinct degrees, each at least $n-1$. Hence $\Delta(F)\ge2n-2$.

The remainder of the paper is organized as follows.
In Section~\ref{sec:construct}, we prove Theorem~\ref{thm:main}.
In Section~\ref{sec:lower}, we show that, for fixed $h$, every
$2h$-path irregular graph obtained by attaching trees to the vertices
of $K_n$ has order $2^{\Omega_h(n)}$.

\section{Proof of the embedding theorem}\label{sec:construct}
\begingroup
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\intextsep}{6pt}
\setlength{\abovecaptionskip}{4pt}
Fix $h\ge1$ and let $G$ be a graph of order $n\ge1$.
We construct $F$ by attaching rooted trees to a connected graph $C$
containing $G$ as an induced subgraph. The number of children fixes each
root degree. Edge labels prescribe degrees at depths $h$ and greater.

Let $C$ be the join of $G$ and a clique of order $\max\{1,n-1\}$.
Write $m=|V(C)|\le2n$ and order the vertices $v_1,\ldots,v_m$
of $C$ with those of $G$ first. Then $\dd_C(v_i)\ge i-1$, since
each original vertex has at least $n-1$ new neighbors and each new
vertex is universal. Set
$$
 D_i=m-2+i,\qquad c_i=D_i-\dd_C(v_i).
$$
Thus $m-1\le D_i\le2m-2$ and $0\le c_i\le m-1$.

We now attach pairwise disjoint trees $T_i$ to $C$, each meeting $C$ only at its root
$v_i$. Give $v_i$ exactly $c_i$ children, so that $\dd_F(v_i)=D_i$.
A nonroot vertex of prescribed degree $r$ in $F$ has $r-1$ children.

Two vertices at the same depth in a rooted tree are at distance $2h$
precisely when their lowest common ancestor lies $h$ levels above them.
Accordingly, the edges from a vertex $u$ to its children receive
distinct labels. The label of $uv$ determines the degree of every
vertex $h$ levels below $u$ in the subtree rooted at its child $v$.

Let $u_0=v_i,\ldots,u_t$ be the path from the root to a vertex $u_t$
at depth $t\ge1$. We associate with $u_t$ a sequence
$(r_0,\ldots,r_{t+h-1})$.
The first $t+1$ entries give the degrees of $u_0,\ldots,u_t$.
For $t<j<t+h$, every descendant of $u_t$ at depth $j$, if any,
has prescribed degree $r_j$. Each child $u_{t+1}$ inherits the
sequence with the label $b_t$ of $u_tu_{t+1}$ appended, so
\begin{equation}\label{eq:delay}
 r_{t+h}=b_t.
\end{equation}

At the root $v_i$, choose $c_i$ distinct labels from
$\{1,\ldots,m-2\}\cup\{D_i\}$, one for each edge to a child.
This set has $m-1$ elements, and $D_i$ is its only root degree.
For the child $u_1$ on an edge labeled $b_0$, set
$$
 r_0=D_i,\qquad r_j=2m+i\quad(1\le j<h),\qquad r_h=b_0.
$$
Thus~\eqref{eq:delay} also holds for $t=0$, and $r_h\le r_0$.

Put $P=3m$, an upper bound on all degrees at depths less than $h$.
For $t\ge0$, let $q_t=P$ if $1\le t<h$ and $q_t=0$ otherwise.
At $u_t$ with $t\ge1$, label the edges to its children, in any
order, with the $r_t-1$ smallest integers greater than $q_t$
outside the set
\begin{equation}\label{eq:avoid}
 \{r_j:\max\{0,t-h\}\le j<t+h\}.
\end{equation}
Such labels exist since the set in~\eqref{eq:avoid} has at most $2h$
elements. If $r_t=1$, the vertex is a leaf and the remaining entries
are unused. Lemma~\ref{lem:height} establishes termination.

For $G=K_2$ and $h=2$, the two children of $v_3$ have sequences
$(4,9,1)$ and $(4,9,4)$ (Figure~\ref{fig:construction}). Each has
eight children, with edge labels $10,\ldots,17$. Only the second
branch extends to depth three.

\begin{figure}[!ht]\centering
\begin{tikzpicture}[x=1pt,y=.88pt,vertex/.style={circle,draw,fill=white,inner sep=0pt,minimum size=12pt,font=\small},every node/.style={font=\small},line cap=round]
\node[vertex] (r) at (0,68) {4};
\node[right] at (11,70) {$v_3$};
\foreach \a/\b/\k in {-98/1/L,98/4/R}{
\node[vertex] (\k) at (\a,39) {9};
\draw[thick] (r)--node[above=2pt]{$\b$}(\k);
\foreach \j in {0,...,7}{
\pgfmathsetmacro{\xx}{\a+22*(\j-3.5)}
\ifnum\b=4
\foreach \d in {-6,0,6}{\draw[black!65] (\xx,1)--({\xx+\d},-14);}
\fi
\node[vertex] (v\k\j) at (\xx,0) {\b};
\draw (\k)--(v\k\j);
}}
\end{tikzpicture}
\caption{Edge labels at $v_3$ and prescribed degrees (circled) for $h=2$.}\label{fig:construction}
\end{figure}
\endgroup

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<10\baselineskip\pagebreak\fi
\begin{lemma}\label{lem:height}
Every attached tree has height at most $H=2mh$.
\end{lemma}
\begin{proof}
Let $u_0,\ldots,u_s$ be a finite path descending from a root.
Suppose $h\le t\le s$ and $r_t=\min_{0\le j\le t}r_j$.
If $s-t\ge h$, we claim that a smaller degree occurs within the
next $h$ levels. Indeed, $u_t$ has a child, so $r_t\ge2$.
If none of $r_{t+1},\ldots,r_{t+h-1}$ is smaller than $r_t$,
then every element of~\eqref{eq:avoid} is at least $r_t$.
As $q_t=0$, the edges to the children of $u_t$ receive the labels
$1,\ldots,r_t-1$. Thus $r_{t+h}=b_t<r_t$.

We prove by induction on $r_t$ that $s-t\le h(r_t-1)$.
If $r_t=1$, then $u_t$ is a leaf and $s=t$. For $r_t\ge2$
the bound is immediate if $s-t<h$. Otherwise, choose the least
$t'>t$ with $r_{t'}<r_t$. Then $t'-t\le h$ and $r_{t'}$
is the minimum of $r_0,\ldots,r_{t'}$. By induction,
$$
 s-t=(t'-t)+(s-t')\le h+h(r_{t'}-1)\le h(r_t-1).
$$
If $s\ge h$, then $r_h\le r_0$ and all intermediate degrees
exceed $2m$. Taking $t=h$ gives $s\le hr_h\le h(2m-2)\le H$.
For $s<h$ the conclusion is immediate.
\end{proof}

Since every vertex has finitely many children, Lemma~\ref{lem:height}
implies that $F$ is finite. By construction, $F$ is connected and
contains $G$ as an induced subgraph. A path in $F$ either lies
in a single tree $T_i$ or uses an edge of $C$.

\begin{lemma}\label{lem:tree}
Every path of length $2h$ in a single tree $T_i$ has ends of
distinct degrees in $F$.
\end{lemma}
\begin{proof}
Let $x$ and $y$ be the ends of such a path, with respective depths
$a\le d$. Let $w$ be their lowest common ancestor, at depth $\ell$.
Then $(a-\ell)+(d-\ell)=2h$, so $\ell=a-h+(d-a)/2$.

\smallskip\noindent\textbf{Case 1.} $a=d$.
Then $\ell=a-h$. The two edges from $w$ towards $x$ and $y$
have distinct labels, which by~\eqref{eq:delay} are the degrees of
$x$ and $y$, respectively (Figure~\ref{fig:paths}(a)).

\smallskip\noindent\textbf{Case 2.} $a<d$.
Let $x'$ be the ancestor of $y$ at depth $a$, possibly $x$
itself. We first show that $\dd_F(x)=\dd_F(x')$. For $a<h$,
all vertices of $T_i$ at depth $a$ have the same degree. For
$a\ge h$, we have $\ell>a-h$. Hence the paths from the root to
$x$ and $x'$ share the edge leaving their common ancestor
at depth $a-h$. Its label prescribes both degrees
(Figure~\ref{fig:paths}(b)).

Since $a+d\ge2h$ and $a<d$, we have $d>h$. Thus the degree
of $y$ is determined by the rule at depth $t=d-h\ge1$.
As $d-a\le2h$, we have $\max\{0,t-h\}\le a<t+h$.
The set in~\eqref{eq:avoid} therefore contains $\dd_F(x')$, giving
$\dd_F(y)\ne\dd_F(x')=\dd_F(x)$.
\end{proof}

\begin{figure}[htbp]\centering
\begingroup
\definecolor{pathink}{HTML}{192532}
\definecolor{pathblue}{HTML}{222222}
\definecolor{pathgold}{HTML}{666666}
\definecolor{pathgrey}{HTML}{526270}
\definecolor{pathguide}{HTML}{ABBAC2}
\resizebox{.96\linewidth}{!}{%
\begin{tikzpicture}[x=1bp,y=1bp,line cap=round,
  every node/.style={anchor=base,inner sep=0pt,outer sep=0pt,text=pathink,
    font=\fontfamily{cmr}\Large\itshape},
  panel/.style={font=\fontfamily{cmr}\normalsize},
  depth/.style={text=pathgrey,font=\fontfamily{cmr}\small},
  guide/.style={draw=pathguide,line width=.55bp,dash pattern=on 1bp off 2.5bp},
  branch/.style={line width=1.75bp}]
  \path[use as bounding box] (0,8) rectangle (442,126);
  \node[panel] at (113,115) {(a)\quad Equal depths};
  \node[panel] at (340,115) {(b)\quad Unequal depths};
  \foreach \level/\ord in {4/99,8/59} {
    \draw[guide] (19,\ord) -- (209,\ord);
    \node[depth,yshift=-3.3bp] at (8,\ord) {\level};
  }
  \foreach \level/\ord in {4/99,6/79,8/59,12/19} {
    \draw[guide] (246,\ord) -- (436,\ord);
    \node[depth,yshift=-3.3bp] at (235,\ord) {\level};
  }
  \draw[branch,pathblue] (114,99) -- (47,59);
  \draw[branch,pathgold] (114,99) -- (181,59);
  \foreach \t in {.25,.5,.75} {
    \path (114,99) -- (47,59) coordinate[pos=\t] (leftstep);
    \path (114,99) -- (181,59) coordinate[pos=\t] (rightstep);
    \fill[pathblue] (leftstep) circle (1.775bp);
    \fill[pathgold] (rightstep) circle (1.775bp);
  }
  \fill[pathink] (114,99) circle (2.775bp);
  \fill[pathblue] (47,59) circle (3.175bp);
  \fill[pathgold] (181,59) circle (3.175bp);
  \node at (126,98) {$w$};
  \node at (47,45) {$x$};
  \node at (181,45) {$y$};
  \draw[branch,pathgrey] (331,99) -- (331,79);
  \draw[branch,pathblue] (331,79) -- (275,59);
  \draw[branch,pathgold] (331,79) -- (409,19);
  \fill[pathgrey] (331,89) circle (1.775bp);
  \fill[pathblue] (303,69) circle (1.775bp);
  \foreach \abscissa/\ord in {344/69,370/49,383/39,396/29}
    \fill[pathgold] (\abscissa,\ord) circle (1.775bp);
  \fill[pathgrey] (331,99) circle (2.775bp);
  \fill[pathink] (331,79) circle (2.775bp);
  \fill[pathblue] (275,59) circle (3.175bp);
  \draw[draw=pathink,fill=white,line width=1.2bp] (357,59) circle (3bp);
  \fill[pathgold] (409,19) circle (3.175bp);
  \node at (321,98) {$z$};
  \node at (317,80) {$w$};
  \node at (275,45) {$x$};
  \node at (369,60) {$x'$};
  \node at (420,18) {$y$};
\end{tikzpicture}%
}%
\endgroup
\caption{The two cases of Lemma~\ref{lem:tree} for $h=4$.
Numbers indicate depths. In (b), the edge from $z$ towards $w$
determines the degrees of both $x$ and $x'$.}\label{fig:paths}
\end{figure}

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<10\baselineskip\pagebreak\fi
\begin{lemma}\label{lem:cross}
Every path of length $2h$ in $F$ that uses an edge of $C$
has ends of distinct degrees.
\end{lemma}
\begin{proof}
Since each tree meets $C$ only at its root, the edges of the path
that lie in $C$ form a nonempty subpath with distinct ends $v_i,v_j$.
Let $s$ be its length. The ends of the original path lie in $T_i$
and $T_j$ at depths $a,d$, respectively, where $a+d=2h-s<2h$.
We may assume $a\le d$, so $a<h$.
The initial sequence determines the degrees through depth $h$.
Since $q_t=3m$ for $1\le t<h$, the degree ranges in $T_i$ are
as follows, with analogous ranges in $T_j$.
$$
\begin{array}{c|c}
 \text{Depth of }u\text{ in }T_i & \text{Possible values of }\dd_F(u)\\ \hline
 0 & D_i\\
 1,\ldots,h-1 & 2m+i\\
 h & \{1,\ldots,m-2\}\cup\{D_i\}\\
 h+1,\ldots,2h-1 & >3m
\end{array}
$$
The second and fourth rows are empty when $h=1$.
If $d<h$, the degrees are distinct since the first two rows have
disjoint ranges and the degree in either row determines the root.
If $d=h$, the end in $T_j$ has degree at most $m-2$ or degree
$D_j$, neither of which is possible at depth $a$ in $T_i$.
If $d>h$, the end in $T_j$ has degree greater than $3m$,
whereas the other end has degree at most $3m$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Lemmas~\ref{lem:tree} and~\ref{lem:cross} show that $F$ is
$2h$-path irregular. At depth $t\ge1$, the set in~\eqref{eq:avoid}
has at most $2h$ elements. Hence each child edge has label
$b_t\le r_t-1+q_t+2h$. This also holds at the root since $b_0\le r_0$.
For a vertex at depth $s$, write $s=j+\ell h$, where $0\le j<h$
and $\ell\ge0$. Iterating the bound along the path from the root
and using~\eqref{eq:delay}, we obtain
$$
 r_s\le r_j+\sum_{p=0}^{\ell-1}q_{j+ph}+2h\ell\le 2P+2H.
$$
Indeed, $r_j\le P$, at most one term in the sum is nonzero, and
$\ell h\le H$ by Lemma~\ref{lem:height}. Thus
$\Delta(F)\le 2m(2h+3)\le4n(2h+3)$.

The height and maximum degree alone yield an upper bound of
$n^{O_h(n)}$ on $|V(F)|$. For a sharper estimate, fix a realization
of $F$ and a root $v_i$. To each vertex of $T_i$ at depth $s$
assign the sequence of positive integers
$$
 a_t=r_t+q_t+2h-b_t\qquad(0\le t<s)
$$
defined along its path from $v_i$. The sequence determines the path
uniquely. Given the vertex at depth $t$, we know $r_t$ and hence
recover the label $b_t=r_t+q_t+2h-a_t$. Exactly one edge to a child
has this label.

By~\eqref{eq:delay}, each $r_t$ with $h\le t<s$ cancels against
$b_{t-h}$. All remaining labels are positive, so
$$
 \sum_{t=0}^{s-1}r_t-\sum_{t=0}^{s-1}b_t
 \le\sum_{t=0}^{\min\{s,h\}-1}r_t\le hP.
$$
Since $\sum_{t=0}^{s-1}q_t\le(h-1)P$ and $s\le H$, it follows that
$$
 \sum_{t=0}^{s-1}a_t\le hP+(h-1)P+2hH\le B,\qquad B=2h(P+H).
$$

Since each $a_t$ is positive, the partial sums form an $s$-element subset of
$\{1,\ldots,B\}$, with the empty set representing the root.
Successive differences, starting from zero, recover the sequence.
Put $x=H/B\le1$. Using $x^s\ge x^H$ for $s\le H$, the binomial
theorem and $1+x\le\ee^x$, we obtain
\begin{align*}
 |V(F)|&\le m\sum_{s=0}^H\binom Bs
 \le mx^{-H}(1+x)^B\le m(\ee B/H)^H\\
 &=m[\ee(2h+3)]^{2mh}\le2n[\ee(2h+3)]^{4nh}.
 \qedhere
\end{align*}
\end{proof}

Following Alavi et al.~\cite{original}, we call
a $k$-path irregular graph \emph{homogeneously $k$-path irregular}
if every vertex is an end of a path of length $k$.

\begin{corollary}\label{cor:hom}
For every even $k\ge2$, every graph is an induced subgraph of a
homogeneously $k$-path irregular graph.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main} to the disjoint union of $G$ and $K_{k+1}$.
In the resulting host $F$, fix $v\in V(F)$ and let $Q$
be a shortest path from $v$ to the embedded clique. If $Q$ has
length at least $k$, its first $k$ edges form the required path.
Otherwise, only the last vertex of $Q$ belongs to the clique, so
$Q$ can be extended within the clique to a path of length $k$.
\end{proof}

\section{A lower bound for hosts obtained by attaching trees}\label{sec:lower}
When $G$ is complete, the graph $C$ in Section~\ref{sec:construct}
is a clique. We show that, for fixed $h$, the order of the host
must grow at least exponentially with the order of the clique,
regardless of the shapes of the attached trees. A branch at a vertex
is a subtree rooted at one of its children.

\begin{lemma}\label{lem:count}
Let $h\ge1$ and $j\ge0$ be integers. Let $T$ be a rooted tree in a
$2h$-path irregular graph $F$ such that every edge of $F$ incident
with a nonroot vertex of $T$ belongs to $T$. Suppose that $v\in V(T)$
has $c$ children and that every vertex $s$ levels below $v$,
$1\le s<h$, has degree at least $2j+1$ in $F$. Then the number of vertices
$jh$ levels below $v$ is at least
\begin{equation}\label{eq:desc}
 2^{j(h-1)}\binom{c}{j}.
\end{equation}
\end{lemma}
\begin{proof}
We proceed by induction on $j$. For $j=0$ we count $v$ itself. Suppose $j\ge1$
and the assertion holds for $j-1$. We may assume $c\ge j$, since
$\binom cj=0$ otherwise.

Select all children of $v$. For each selected vertex $z$ at distance
$s$ below $v$, $1\le s<h$, select a child of $z$ if and only if
its subtree contains no vertex of degree at most $2j-2$ exactly
$h$ levels below $z$. At that level, vertices in distinct branches
at $z$ are joined by a path of length $2h$ through $z$. Each of
the degrees $1,\ldots,2j-2$ therefore excludes at most one branch.
Since $z$ has $\dd_F(z)-1\ge2j$ children, at least two are selected.
Thus each branch at $v$ contains at least $2^{h-1}$ selected
vertices $h$ levels below $v$. For $h=1$ the first step suffices.

Let $y$ be such a vertex and $u$ any descendant $s$ levels below
$y$, where $1\le s<h$. The vertex $z$ on the path from $v$ to
$y$ at distance $s$ from $v$ lies $(h-s)+s=h$ levels above $u$.
The selection rule at $z$ applies to the entire branch towards $y$,
including $u$. Hence $\dd_F(u)\ge2j-1=2(j-1)+1$, as
required for induction at $y$.

In each branch at $v$, collect the selected vertices $h$ levels
below $v$ into a set. The minimum degrees in these sets are distinct
by the same path argument at $v$.

Write $Y_1,\ldots,Y_c$ for the sets in increasing order of their
minimum degrees. Each $y\in Y_i$ has $c_y=\dd_F(y)-1\ge i-1$
children. The subtrees rooted at the selected vertices at this level are disjoint, so induction and
$|Y_i|\ge2^{h-1}$ give at least
$$
 2^{(j-1)(h-1)}\sum_{i=1}^c\sum_{y\in Y_i}\binom{c_y}{j-1}
 \ge 2^{j(h-1)}\sum_{i=1}^c\binom{i-1}{j-1}
 =2^{j(h-1)}\binom cj
$$
vertices $jh$ levels below $v$.
\end{proof}

\begin{theorem}\label{thm:lower}
Let $h\ge1$ and $n\ge2h+1$ be integers. Suppose $F$ is obtained
from $K_n$ by attaching one rooted tree to each clique vertex.
The trees are pairwise disjoint and each meets the clique only at its
root. If $F$ is $2h$-path irregular, then
$$
 |V(F)|\ge 2^{h\lfloor(n-1)/4\rfloor}.
$$
\end{theorem}
\begin{proof}
Put $j=\lfloor(n-1)/4\rfloor$. Among vertices at depths $1,\ldots,h-1$,
each degree in $\{1,\ldots,2j\}$ occurs in at most one tree.
Otherwise, let $x,y$ be vertices of equal degree at such depths
$a,b$ in distinct trees. Since $2\le2h-a-b\le n-1$, the clique
contains a path of length $2h-a-b$ joining their roots. The two trees
are disjoint and meet the clique only at their roots. Extending this
path to $x$ and $y$ therefore gives a path of length $2h$ with
equal-degree ends, a contradiction. Hence at least $n-2j$ roots
satisfy the degree condition of Lemma~\ref{lem:count}. For $h=1$
or $j=0$, every root satisfies it.

Since $n\ge2h+1$, any two roots are joined in the clique by a path
of length $2h$. Their degrees are distinct, as are their numbers
of children, obtained by subtracting $n-1$. Among the roots satisfying
the degree condition, some root therefore has at least
$n-2j-1\ge2j$ children. By~\eqref{eq:desc},
$|V(F)|\ge2^{j(h-1)}\binom{2j}{j}\ge2^{jh}$.
The last inequality follows by choosing one element from each of
$j$ disjoint pairs.
\end{proof}
\bigskip
\noindent\textbf{Declaration of generative AI and AI-assisted technologies}\par
\nobreak\smallskip
{\raggedright\hyphenpenalty=10000
\noindent The authors used a large language model to explore mathematical ideas,
check arguments, organize the manuscript and edit the language. They
take responsibility for all statements, proofs, references and final text.\par}

\medskip
{\small\raggedright
\noindent\textsc{Guoqing Wang}\\
School of Mathematical Sciences, Tiangong University, Tianjin 300387, P.R. China\\
\textit{E-mail address}\quad\href{mailto:gqwang1979@aliyun.com}{\texttt{gqwang1979@aliyun.com}}\par
\medskip
\noindent\textsc{Jun Yue}\\
School of Mathematical Sciences, Tiangong University, Tianjin 300387, P.R. China\\
\textit{E-mail address}\quad\href{mailto:yuejun06@126.com}{\texttt{yuejun06@126.com}}\par}
\end{document}